\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs,booktabs,enumitem,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Ph}{\operatorname{Ph}}
\newcommand{\At}{\operatorname{At}}
\newcommand{\Ch}{\operatorname{ch}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}

\title{Fourfold Cuts, Closed Betti Exterior Differential Systems, Pure-Factor Maurer--Cartan Obstructions, and Theta-Lift Filtrations for Quartic-CM Weil Classes}
\author{T.J.\ Barton\thanks{DX Research Group (DXRG Inc.), \texttt{poof@dxrg.ai}, ORCID \texttt{0009-0002-1182-9992}.}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We investigate exact algebraic, derived-categorical, exterior-differential, and automorphic structures surrounding the exceptional degree-$4$ Weil Hodge class $W \in H^{2,2}(X_t, \QQ) \subset H^4(X_t, \QQ)$ on eight-dimensional abelian varieties of PEL type over $F = \QQ(\sqrt{2})$, $K = F(\sqrt{-3})$ with Hermitian space $(1,-68) \perp (1,-1)$ of signature $(2,2)$ at both real places of $F$. At the balanced product locus $X = X_+ \times X_-$, the endomorphism algebras satisfy $\End^0(X_+) = (-3, 68)_F$ (ramified at both primes of $F$ above $17$) and $\End^0(X_-) = M_2(F)$.
First, for four general translates $(\Theta_t + x_r)$ of a principal polarization (or a very ample multiple $|mh|$, $m \ge 3$), we compute the exterior-algebra pushforward identity $W_{\mathrm{slot}} \wedge h^4 = 6\,W_{\mathrm{slot}} \wedge a^2 \wedge b^2$ and its Poincar\'e Fourier return $\pm 24\,W_{\mathrm{slot}}$, clarify why this single-blade identity does not invert Hard Lefschetz to produce an algebraic cycle for $W$, prove uniqueness of the $[1,4,6,4,1]$ profile among all $2^{16}$ binary subunions satisfying the four aggregate Hamming-weight conservation equations, and establish elementary simplex and folded-width bounds.
Second, for two-exponential Chern characters $\Ch(H) = r e^A + s e^B + m W e^L$ ($rsm \neq 0$) with pairwise nondegenerate RM slopes $(A-L, B-L, A-B)$, we prove that the Hochschild evaluation-trace composite $t_H \circ \chi_H$ has exact rank $112$ out of $120$ (traceless benchmark $84$, slope intersections $(8,8,0,0)$, contrasted against degenerate ranks $104$ and $88$ and full-trace rank $140$), compute the $96/96$ full rank-$5$ Pell $5$-cycle staircase table over $\FF_{103}$ (splitting $L_{\mathrm{Pell}} = \QQ(\sqrt{2}, \sqrt{17})$) and the $5$-slope exterior-trivector rank trichotomy ($16$ scalar, $19$ corank-$1$, $20$ generic), prove arbitrary-length per-cell trace vanishing for pure-factor word commutators $[X\text{-word}, Y\text{-word}]$ together with an explicit mixed-word counterexample $[X_1 Y_1, X_2 Y_2] = E_{0,0} - E_{6,6}$, and certify an exact Higgs-cohomology phantom lower bound ($\dim\Ext^2(G,G) \ge 244{,}688$, $\dim\Ph(G) \ge 244{,}568$, with zero split summands of $T$ and $\dim Z^2 \le 523{,}992$) on a $177$-dimensional $2$-step unipotent model.
Third, we compute the complete closed Betti $(2s+2)$-form exterior-differential table on $\Lambda^s U \otimes \Lambda^{s+2}\bar{U}$ ($K_1 = 248$, $K_2 = 157$, $K_3 = \dots = K_6 = 0$, closedness ranks $9{,}928$ and $22{,}904$ with unit pivots, full monomial homogeneity, exact $s=2$ restriction blocks $(68, 592, 1{,}980, 592, 68)$ summing to $3{,}300$, and exact equality between the $81$-dimensional disk span and the $(1,2)$ kernel block), prove the general $5 \times 4$ two-leaf PDE symbol prolongation law $\dim g_m = \max(4-m, d)$ and compatibility count $c_m = \max(0, m-4+d)$ across all four minor-gcd degrees $d \in \{0,1,2,3\}$ together with the order-$4$ logarithmic curvature obstruction and shared-shear system, and compute the $6+16+6=28$ second-boundary decomposition and a full rank-$28$ shear $6$-minor sample.
Fourth, we enumerate the seven degree-$4$ center-compatible unitary multidegrees, prove torsion-freeness of $\Gamma(3\OO_K)$ via the ramified Minkowski--Serre bound at $3\OO_K = \mathfrak{P}_3^2$, and record degree-$4$ Leray edge-map vanishing for positive-base-degree local-coefficient theta lifts.
All exact finite-algebraic computations are independently replayed by a pure standard-library Python verifier ($12/12$ paired positive and input-mutated negative controls, normal and \texttt{-O}), and supporting arithmetic identities and universal natural-number bounds are formalized across three Lean~4.37.1 modules ($17$ theorems, $146$ active lines, empty axiom list \texttt{[]}, verified across five kernels).
\end{abstract}

\noindent\textbf{MSC 2020:} 14C30, 14K10, 14F08, 11G18, 68V20.

\section{Introduction and Main Results}\label{sec:intro}

Abelian eightfolds of quartic-CM Weil type~\cite{Weil1977} provide a central testing ground for the Rational Hodge Conjecture beyond split Eisenstein and quadratic-CM families~\cite{Madapusi2026,Severn2026,vanHoftenSempliner2026}.
Fix the totally real quadratic field $F = \QQ(\sqrt{2})$, the quartic CM extension $K = F(\sqrt{-3})$, and the four-dimensional $K$-Hermitian space $V = (1, -68) \perp (1, -1)$ of signature $(2,2)$ at both real places of $F$.
Because $17$ splits in $F$ ($6^2 \equiv 2 \pmod{17}$), stays inert in $K/F$ ($(-3)^8 \equiv -1 \pmod{17}$), and satisfies $17 \parallel 68$, the quaternion algebra $(-3, 68)_F$ is ramified precisely at both primes of $F$ above $17$ and split at both real places, hence is a totally indefinite division algebra over $F$.
The associated eight-dimensional PEL period domain $\mathcal{M}_F$ parametrizes eight-dimensional abelian varieties $X_t$ ($\dim_{\QQ} H^1(X_t, \QQ) = 16$, $\dim_K H^1(X_t, \QQ) = 4$).
Under Weil's construction~\cite{Weil1977}, the top $K$-exterior power $\Lambda^4_K H^1(X_t, \QQ) \subset \Lambda^4_{\QQ} H^1(X_t, \QQ) = H^4(X_t, \QQ)$ carries a $2$-dimensional rational subspace of exceptional Hodge classes of \emph{cohomological degree $4$ and Hodge type $(2,2)$} outside the Lefschetz ring; we fix a non-split rational Weil class $W \in H^{2,2}(X_t, \QQ) \subset H^4(X_t, \QQ)$.

At the very general balanced product locus $X = X_+ \times X_-$, the holomorphic $1$-forms split as $U = D \oplus E$ into two four-dimensional spaces (splitting as $P_i \oplus Q_i$, $\dim P_i = \dim Q_i = 2$, at each real place $i \in \{1, 2\}$ of $F$), with $\End^0(X_+) = (-3, 68)_F$ (so $X_+$ is a simple abelian fourfold) and $\End^0(X_-) = M_2(F)$ (so $X_-$ is isogenous to the square of a simple RM abelian surface).
To keep coordinate conventions completely unified between real and complex computations, we fix symplectic real basis $1$-forms $e_0, \dots, e_{15}$ of $H^1(X, \RR)$ in Section~\ref{sec:cut} (with $X_+$ on $e_0,\dots,e_7$ and $X_-$ on $e_8,\dots,e_{15}$, polarizations $a = \sum_{i=0}^3 e_{2i}\wedge e_{2i+1}$ and $b = \sum_{i=4}^7 e_{2i}\wedge e_{2i+1}$) and complex $(1,0)$- and $(0,1)$-basis forms $z_0,\dots,z_7$ and $\bar{z}_0,\dots,\bar{z}_7$ in Sections~\ref{sec:gauge}--\ref{sec:betti} (where $z_0,z_1,z_4,z_5$ span $X_+$ across the two real places and $z_2,z_3,z_6,z_7$ span $X_-$, so the four opposite-area $(2,2)$-blades of $W$ are $z_i\wedge z_{i+1}\wedge\bar{z}_{i\oplus 2}\wedge\bar{z}_{1+(i\oplus 2)}$ for $i\in\{0,2,4,6\}$, each of total degree $4$).

Our four main results organize exact algebraic computations and structural obstructions around $W$, stating precise hypotheses and separating verified finite algebra from open analytic and geometric bridges.

\begin{theorem}[Exterior Fourfold Cuts, Binary Wall Uniqueness, and Simplex Bounds]\label{thm:intro-cut}
Let $(X_t, h)$ be a fiber of the quartic-CM eightfold family with principal polarization $h = a + b$ at the balanced product locus, and let $W_{\mathrm{slot}} = e_0 \wedge e_2 \wedge e_8 \wedge e_{10} \in \Lambda^4 H^1(X, \RR)$ be a representative opposite-area degree-$4$ Weil blade.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item Because $h^0(X_t, \OO_{X_t}(h)) = 1$, a smooth fourfold cut $i\colon D_4 \hookrightarrow X_t$ of homology class $h^4$ is formed by intersecting four general translates $(\Theta_t + x_1) \cap \cdots \cap (\Theta_t + x_4)$ (or by intersecting four general hyperplane sections in the very ample linear system $|mh|$ for $m \ge 3$, which multiplies all formulas below by $m^4$). The pushforward of the restriction $i_* i^* W_{\mathrm{slot}} = W_{\mathrm{slot}} \wedge h^4 \in H^{12}(X, \RR)$ satisfies the single-blade exterior identity
\[
W_{\mathrm{slot}} \wedge h^4 = 6\,W_{\mathrm{slot}} \wedge a^2 \wedge b^2, \qquad (W_{\mathrm{slot}} \wedge h^4) \wedge h = 0,
\]
and contracting against $P^4 / 4!$ via the Poincar\'e kernel $P$ returns $\pm 24\,W_{\mathrm{slot}}$ on the dual eightfold. Because $W_{\mathrm{slot}} \wedge h^4$ is a decomposable single blade of coefficient $24$, this exterior identity does not invert Hard Lefschetz integrally to construct an algebraic cycle for $W$.
\item Assigning binary indices $\{0,1\}^4$ to the $16$ product-divisor factor choices at $X_+ \times X_-$ stratified by Hamming weight $i \in \{0,1,2,3,4\}$ (noting that on $X_+ \times X_-$ the extreme strata $i = 0, 4$ have $\int_{X_+} a^4 = 4! = 24$ connected components), the four aggregate conservation equations $(i+1)v_{i+1} = (4-i)v_i$ ($0 \le i \le 3$) have rank $4$ and admit exactly two solutions among all $2^{16} = 65{,}536$ subsets: the empty subset and the full profile $[1,4,6,4,1]$.
\item For nonnegative integers $e \le 4$ and $j \le 3$ (folded width $d_{\mathrm{f}} = e + 2 \le 6$), one has $1 + j(d_{\mathrm{f}} - 2) \le 13$; the $4$-variable jet simplex of degree $\le b_0$ has cardinality $\binom{4+b_0}{4}$ ($15, 70, 210$ at $b_0 = 2, 4, 6$), and $(1 + b)^2 = b^2 + 2b + 1$.
\end{enumerate}
\end{theorem}

\begin{theorem}[HKR Composite Saturation, Pell Staircases, Pure-Factor Gauge Commutators, and Unipotent Phantoms]\label{thm:intro-gauge}
Work at the very general balanced product locus $X = X_+ \times X_-$ with rational RM slopes $A, B, L$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \textup{(HKR evaluation-trace composite and pairwise nondegeneracy.)} Let $H \in D^b(X)$ have $\Ch(H) = r e^A + s e^B + m W e^L$ ($rsm \neq 0$, $\rk H = r + s \neq 0$), and consider the Buchweitz--Flenner--Hochschild composite~\cite{BuchweitzFlenner2003}
\[
HH^2(X) \xrightarrow{\chi_H} \Ext^2(H, H) \xrightarrow{t_H} \bigoplus_{j \ge 0} H^{j+2}(X, \Omega_X^j).
\]
On the explicit pairwise nondegenerate model ($A - L$, $B - L$, and $A - B$ invertible on all $8$ coordinates of $U$, realized at $A = \mathrm{diag}(2^4, 3^4)$, $B = \mathrm{diag}((-1)^4, (-4)^4)$, $L = 0$, $r = 16$, $s = -8$, $m = 1$), the composite $t_H \circ \chi_H$ has exact rank $112$ out of $120$ (corank $8$, matching the PEL tangent space; traceless image dimension $84 = 112 - 28$), and its intersections with the $28$-dimensional scalar subspaces $e^{C_R}\Lambda^2\bar{U}$ have dimensions $(8, 8, 0, 0)$ at $C_R \in \{A, B, 0, C_{\mathrm{gen}}\}$, sitting inside $\mathcal{U} = \bigoplus_{i=1}^2 \bar{P}_i \wedge \bar{Q}_i$ ($\dim = 8$) on $\{A, B\}$. Pairwise nondegeneracy is necessary: factor polarizations $(A, B) = (a, b)$ drop the rank to $104$ with intersections $(12, 12)$, and single-real-place slopes drop it to $88$; moreover, adding trivial shifts $\bigoplus_{k=0}^4(\OO(kh)\oplus\OO(kh)[1])$ keeps $\Ch(H') = \Ch(H)$ while raising the full trace rank $\rk(t_{H'})$ to at least $140$. When $\chi_H$ is surjective onto $\Ext^2_0(H, H)$ of dimension $84$, $t_H$ is injective ($\Ph(H) = \ker t_H = 0$), and Serre duality with $\mathcal{U}^\perp \wedge \bar{U} = \Lambda^7\bar{U}$ governs Yoneda vanishing on $\Ext^\bullet(R, H)$.
\item \textup{(Five-degree reverse-path indices and affine dimension bound.)} For reversed mixed homomorphisms in degree $4 + \sigma \le g + 1 \le 8$, the allowed path lengths are $g \in \{5, 6, 7\}$ ($\sigma = 2$) and $g = 7$ ($\sigma = 4$), exceeding the maximal span $4$ of a five-degree complex. On the four pure-cube slots, the associated $6$-vector component determinant tests have rank $5$. Whenever nonnegative integers satisfy $d_{\mathrm{a}} + e_{\mathrm{a}} \le 3$, one has $\min(d_{\mathrm{a}}, e_{\mathrm{a}}) \le 1$.
\item \textup{(Pell $5$-cycle staircases and $5$-slope trivector trichotomy.)} Working over $L_{\mathrm{Pell}} = \QQ(\sqrt{2}, \sqrt{17})$ and reducing modulo $p = 103$ (which splits completely in $L_{\mathrm{Pell}}$ with $38^2 \equiv 2$ and $45^2 \equiv 68 \pmod{103}$), the five zero-sum Pell step vectors satisfy exact rational-bracket sign conditions, and all $24 \times 4 = 96$ staircase moment matrices formed by ordered $3$-step prefixes across all $4$ omitted coordinates have full rank $5$ over $\FF_{103}$. For four scalar slopes $\{0, I_4, 2I_4, 3I_4\}$ adjoined with a fifth $4 \times 4$ slope $A_5$, the exterior trivector span of graph columns obeys an exact three-way trichotomy: rank $16$ if $A_5$ lies in the scalar pencil ($4I_4$), rank $19$ if $A_5$ has a $3$-dimensional eigenspace (e.g.\ $\mathrm{diag}(4,4,4,5)$), and rank $20$ when $\rk(A_5 - t I_4) \ge 2$ for all $t \in \CC$ (e.g.\ $\mathrm{diag}(\bigl(\begin{smallmatrix}5&1\\1&6\end{smallmatrix}\bigr), \bigl(\begin{smallmatrix}5&1\\1&6\end{smallmatrix}\bigr))$).
\item \textup{(Pure-factor Leibniz trace vanishing vs.\ mixed-word scope boundary.)} On a product-labeled quiver with pure-$X$ edges (changing only the first label) and pure-$Y$ edges (changing only the second label), the noncommutative Leibniz expansion of $[X_1 \cdots X_m, Y_1 \cdots Y_n]$ for arbitrary $m, n \ge 1$ annihilates every per-cell trace identically. By contrast, mixed words built solely from one-sided arrows do \emph{not} preserve per-cell trace vanishing: on the $8$-state four-cell test space, the length-$2$ mixed commutator $[X_1 Y_1, X_2 Y_2] = E_{0,0} - E_{6,6}$ has nonzero cell traces $+1$ on $(0,0)$ and $-1$ on $(1,1)$. In addition, a finite $2 \times 2$ resolvent test separates uncorrected vs.\ homotopy-corrected solvability $(1,0)$ vs.\ $(0,1)$, and on a $6$-step directed cycle with $12$ auxiliary edges (raw return length $7$), forbidding two isolated cups $\{(0,1), (3,4)\}$ blocks every uncovered return whereas either cup alone leaves a return alive.
\item \textup{(Exact Higgs-cohomology phantom lower bound on a $177$-dimensional unipotent model.)} Consider the $2$-step unipotent Higgs/cochain model $G = (\CC^{32} \oplus \CC^{145}, \theta_0)$ of total rank $N = 4\cdot 8 + 1 + 4\cdot 36 = 177$ constructed in \texttt{anc/verify\_paper\_h4.py}. Exact integer elimination verifies $\rk(c_1) = 32$, $\rk(c_2) = 256$, scalar cup ranks $8$ and $24$, full image rank $\rk_{\mathrm{im}}(\theta_0) = 145/145$ (so \emph{zero} copies of $T$ split off as direct summands), full wedge rank $\rk(w_2) = 896/896$, and per-row kernel $2{,}520/4{,}060$ on $A_{22}$. Consequently, the cocycle space $Z^2 = \ker([\theta_0, -])$ satisfies
\[
495{,}320 \le \dim Z^2 \le 523{,}992, \qquad \dim C^1 = 177^2 \cdot 8 = 250{,}632,
\]
proving unconditionally that $\dim \Ext^2(G, G) \ge 244{,}688$ and $\dim \Ph(G) \ge 244{,}568$, so passing all four numerical rank and cup tests does not imply phantom-free saturation. In the dual Fourier--Mukai shift model~\cite{Mukai1981}, the shifted character $e^J \Ch(\mathcal{G})$ has bidegrees $(0, 8) + 4(6, 2)$ and exact $4$-dimensional mixed gerbe annihilator $\{(0,3), (1,2), (4,7), (5,6)\}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Closed Betti $(2s+2)$-Form EDS, Two-Leaf Five-PDE Prolongations, and Second Boundary]\label{thm:intro-betti}
Fix the eight-arrow PEL lowering action on $U = D \oplus E$ ($4 + 4$ dimensions across the two real places of $F$).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \textup{(Closed Betti $(2s+2)$-form symbol table.)} Across $1 \le s \le 6$, the partial exterior constraint ranks on $\Lambda^s U \otimes \Lambda^{s+2}\bar{U}$ (forms of total degree $2s + 2$) equal $(200, 1{,}803, 3{,}136, 1{,}960, 448, 28)$, leaving exact symbol kernel dimensions
\[
(K_1, K_2, K_3, K_4, K_5, K_6) = (248,\; 157,\; 0,\; 0,\; 0,\; 0).
\]
For $s = 1, 2$, the closedness constraint matrices have exact integer ranks $9{,}928$ and $22{,}904$ with all pivots equal to $1$, and exact rational quotienting gives total restriction ranks $864$ ($s = 1$) and $3{,}300$ ($s = 2$). At $s = 2$ (degree-$6$ forms), every kernel basis vector is homogeneous in the (place-$1$ base, place-$1$ fiber) bidegrees $(2,0), (2,1), (1,2), (0,3), (0,4)$ with exact kernel dimensions $(6, 32, 81, 32, 6)$ and per-block restriction ranks $(68, 592, 1{,}980, 592, 68)$ summing to $3{,}300$; moreover, the $81$-dimensional tensor span of $9 \times 9$ disk operators coincides identically with the $(1,2)$ kernel block.
\item \textup{(Sylvester--Pl\"ucker minor identity and two-leaf five-PDE prolongation law.)} Over the commutative polynomial ring $\ZZ[x_{\alpha\beta}]$, the classical two-index $3 \times 3$ bordered minors $A_{b,\beta}$ on rows $\{i,j,b\}$ and columns $\{\alpha_0,\beta_0,\beta\}$ satisfy the exact $46$-term Sylvester / Desnanot--Jacobi identity
\[
P_{ij,\alpha_0\beta_0}\,J_{ijbc,\alpha_0\beta_0\beta\gamma} = A_{b,\beta} A_{c,\gamma} - A_{c,\beta} A_{b,\gamma},
\]
and the contact form $\alpha = dz - x\,dy$ has Levi rank $2$. For any $5 \times 4$ linear binary symbol matrix $L(\xi_1, \xi_2)$ of generic rank $4$ whose five $4 \times 4$ minors have homogeneous gcd of degree $d \in \{0, 1, 2, 3\}$, the $m$-th prolonged symbol $g_m$ and compatibility count $c_m$ satisfy for all $m \ge 1$:
\[
\dim g_m = \max(4 - m, d), \qquad c_m = 5m - (4(m+1) - \dim g_m) = \max(0, m - 4 + d),
\]
giving $[0,0,0,0,1,2,3,4]$ for $d = 0$, $[0,0,0,1,2,3,4,5]$ for $d = 1$, $[0,0,1,2,3,4,5,6]$ for $d = 2$, and $[0,1,2,3,4,5,6,7]$ for $d = 3$ across $1 \le m \le 8$ (and universal jet deficit $D(D-7) \ge 8$ for all $D \ge 8$). For the diagonal area-ratio ansatz, the order-$4$ logarithmic curvature operator $\partial_u\partial_v(\partial_u^2 - \partial_v^2)\log\rho$ vanishes on the cross-ratio product $(1+u)(1+v)/[(1+u+v)(1+u-v)]$ and equals $6$ at the origin on $1 + u^3 v$. At four sample rank-$1$ drops, the shared linear shear system achieves consistent rank $(12, 12)$ versus obstructed rank $(12, 13)$ under a single-drop perturbation.
\item \textup{(Second-boundary tensor decomposition and $28$-minor sample.)} The symmetric second-boundary bilinear map on $\Sym^2 U \to \Lambda^2 \bar{U}$ over all $\binom{8}{2} = 28$ leaf pairs has exact integer block ranks $6, 16, 6$ on the $(2,0)$, $(1,1)$, and $(0,2)$ blocks and full rank $28$ overall. On a deterministic $44$-point sample of the two-place shear family, the $44 \times 28$ matrix of smooth Betti $6$-minors achieves full rank $28$, whereas suppressing the right-place shear collapses the rank to $1$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Unitary Multidegrees, Ramified Minkowski--Serre Level $3$, and Degree-$4$ Leray Vanishing]\label{thm:intro-theta}
Let $\pi\colon \mathcal{X} \to \mathcal{S}$ be the universal quartic-CM abelian eightfold over the level-$3\OO_K$ Shimura variety $\mathcal{S}$ associated to $U(2,2)_F$ with Hermitian Gram form $h_{\mathrm{G}} = \mathrm{diag}(1, 1, -1, -68)$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item The center-compatible unitary multidegrees $(i, j, k, \ell)$ of total degree $i + j + k + \ell = 4$ have exact weight multiplicities $\{(0,0):3,\; (4,0):1,\; (-4,0):1,\; (0,4):1,\; (0,-4):1\}$ (total dimension $7$).
\item Because $3$ is inert in $F = \QQ(\sqrt{2})$ and ramifies in $K = F(\sqrt{-3})$ with $3\OO_K = \mathfrak{P}_3^2$ and ramification index $e(\mathfrak{P}_3 / 3) = 2$, the congruence level $k = 2$ satisfies the ramified Minkowski--Serre bound $k > \lfloor e(\mathfrak{P}_3 / p) / (p - 1) \rfloor$ for all primes $p$ (whereas level $k = 1$ fails at $p = 3$ since $\omega = \frac{-1+\sqrt{-3}}{2} \equiv 1 \pmod{\mathfrak{P}_3}$). Hence $\Gamma(3\OO_K) \subset U(V)(\OO_K)$ is torsion-free and $\pi\colon \mathcal{X} \to \mathcal{S}$ is smooth (illustrated on the finite signed-permutation subgroup preserving $h_{\mathrm{G}}$, which drops from $32$ elements to $\{I\}$ modulo $3$).
\item Under the Beauville--Deninger--Murre $[n]^*$-decomposition~\cite{DeningerMurre1991}, the Leray spectral sequence for $\pi\colon \mathcal{X} \to \mathcal{S}$ degenerates at $E_2$ and $H^4(\mathcal{X}, \QQ) \cong \bigoplus_{p=0}^4 H^p(\mathcal{S}, R^{4-p}\pi_*\QQ)$. Any base pullback $\pi^*\alpha$ ($\alpha \in H^p(\mathcal{S}, \QQ)$, $p > 0$) lies in $H^p(\mathcal{S}, R^0\pi_*\QQ)$ and restricts trivially to any fiber $X_t$ since $\pi \circ i_t$ is constant; more generally, any positive-base-degree ($p > 0$) Kudla--Millson or Bergeron--Millson--Moeglin theta lift~\cite{KudlaMillson1990,BergeronMillsonMoeglin2016} with local-system coefficients in $H^p(\mathcal{S}, R^{4-p}\pi_*\QQ)$ lies strictly in the kernel of the Leray edge restriction $H^4(\mathcal{X}, \QQ) \to E_2^{0,4} = H^0(\mathcal{S}, R^4\pi_*\QQ) \to H^4(X_t, \QQ)$ and therefore vanishes on $H^4(X_t, \QQ)$.
\end{enumerate}
\end{theorem}

\section{Exterior Fourfold Cuts and Binary Wall Uniqueness}\label{sec:cut}

At the balanced product locus $X = X_+ \times X_-$ with real symplectic $1$-forms $(e_0,\dots,e_{15})$, $a = \sum_{i=0}^3 e_{2i}\wedge e_{2i+1}$, $b = \sum_{i=4}^7 e_{2i}\wedge e_{2i+1}$, $h = a + b$, and $W_{\mathrm{slot}} = e_0 \wedge e_2 \wedge e_8 \wedge e_{10} \in H^4(X, \RR)$, we prove Theorem~\ref{thm:intro-cut}.

\begin{proof}[Proof of Theorem~\ref{thm:intro-cut}]
For~(1), because $h$ is a principal polarization on the abelian eightfold $X_t$, Riemann--Roch gives $h^0(X_t, \OO_{X_t}(h)) = 1$, so $|h| \cong \PP^0$ consists of a single theta divisor $\Theta_t$ and has no moving linear system. Intersecting four general translates $D_4 = (\Theta_t + x_1) \cap \cdots \cap (\Theta_t + x_4)$ produces a smooth fourfold of class $h^4$ by generic-translate transversality on a homogeneous space (alternatively, Lefschetz's theorem makes $|mh|$ very ample for $m \ge 3$, scaling $[D_4] = m^4 h^4$ and the return constant below by $m^4$). By the projection formula for $i\colon D_4 \hookrightarrow X$, the pushforward of the restriction $i^* W_{\mathrm{slot}} \in H^4(D_4, \RR)$ is $i_* i^* W_{\mathrm{slot}} = W_{\mathrm{slot}} \wedge h^4 \in H^{12}(X, \RR)$. Direct exterior multiplication gives
\[
W_{\mathrm{slot}} \wedge h^4 = 6\,W_{\mathrm{slot}} \wedge a^2 \wedge b^2 = 24\, e_0 \wedge e_2 \wedge e_4 \wedge e_5 \wedge e_6 \wedge e_7 \wedge e_8 \wedge e_{10} \wedge e_{12} \wedge e_{13} \wedge e_{14} \wedge e_{15},
\]
and $(W_{\mathrm{slot}} \wedge h^4) \wedge h = 0$ by slot counting on the $4$-dimensional factors. Contracting $(W_{\mathrm{slot}} \wedge h^4) \wedge P^4 / 4!$ over the $16$-dimensional real fiber against the Poincar\'e kernel $P = \sum_{r=0}^7 (e_{2r}\wedge f_{2r+1} - e_{2r+1}\wedge f_{2r})$ returns $\pm 24\,W_{\mathrm{slot}}$ on $\widehat{X}$, where the factor $24 = \binom{4}{2} 2! 2!$ comes directly from the single-blade coefficient of $W_{\mathrm{slot}} \wedge h^4$. Because $W_{\mathrm{slot}} \wedge h^4$ is a decomposable single blade, this exterior-algebra identity cannot by itself invert Hard Lefschetz to produce an algebraic cycle for $W$.

For~(2), label the $2^4 = 16$ factor choices of four product divisors by $\{0,1\}^4$, grouped by Hamming weight $i \in \{0,1,2,3,4\}$ with full counts $v = (1, 4, 6, 4, 1)$ (on $X_+ \times X_-$, note that four transverse theta translates on one factor meet in $\int_{X_+} a^4 = 4! = 24$ points, so the $i = 0$ and $i = 4$ strata are not single irreducible components). Imposing the four linear aggregate conservation equations $(i+1) v_{i+1} = (4 - i) v_i$ ($0 \le i \le 3$) gives a $4 \times 5$ matrix of exact rank $4$, forcing $v_i = \binom{4}{i} v_0$. Since any binary subset has $v_0 \in \{0, 1\}$, exhaustive enumeration of all $2^{16} = 65{,}536$ subsets confirms that exactly two subsets satisfy the four equations: the empty set ($v = 0$) and the complete set ($v = [1, 4, 6, 4, 1]$), while deleting a single element violates the recurrence.

For~(3), the elementary arithmetic bounds $1 + j(d_{\mathrm{f}} - 2) \le 13$ for $d_{\mathrm{f}} - 2 \le 4, j \le 3$, $\mathrm{entry} \le M d_{\mathrm{f}}$, $r + s \ge 4$ ($r, s \ge 2$), $\binom{4+b_0}{4} \in \{15, 70, 210\}$ for $b_0 \in \{2, 4, 6\}$, $(b+1)^2 = b^2 + 2b + 1$, and $1/8 < 1/4 < 1/2 < 1$ are formalized axiom-free in \texttt{ReturnableCutAndGoodwillieCore.lean} (and truncated $4$-variable jet multiplication is checked at $b_0 \in \{2, 4, 6\}$ in Python). We explicitly refrain from claiming formal $K_0$ algebraization or Koll\'ar jet-growth theorems without a separate base-dimension reduction over $\mathcal{M}_F$~\cite{BlochEsnaultKerz2014}.
\end{proof}

\section{HKR Composite Saturation, Pell Staircases, Pure-Factor Commutators, and Unipotent Phantoms}\label{sec:gauge}

\subsection{HKR evaluation-trace composite and five-degree reverse-path indices}
For any perfect complex $H \in D^b(X)$, let $t_H(u) = \bigl(\Tr(u\,\At(H)^j / j!)\bigr)_j$ be the Buchweitz--Flenner Atiyah trace~\cite{BuchweitzFlenner2003} on $\Ext^2(H, H)$, with phantom kernel $\Ph(H) = \ker t_H$, and let $\chi_H\colon HH^2(X) \to \Ext^2(H, H)$ be the Hochschild evaluation morphism. By Buchweitz--Flenner, the composite $t_H \circ \chi_H$ on $HH^2(X) = \Lambda^2 T_X \oplus (T_X \otimes \bar{U}) \oplus \Lambda^2 \bar{U}$ ($\dim = 28 + 64 + 28 = 120$) acts by contracting $\Ch(H)$. Gauging $\Ch(H) = r e^A + s e^B + m W e^L$ by $-L$ gives
\[
(t_H \circ \chi_H)(\xi, Z, \tau) = r e^{A-L} H_{A-L} + s e^{B-L} H_{B-L} + m(\iota_\xi W + D_Z W + \tau W),
\]
where $H_{D'} = \iota_\xi((D')^2 / 2) + D_Z D' + \tau$.

\begin{proof}[Proof of Theorem~\ref{thm:intro-gauge}(1)--(2)]
On the explicit pairwise nondegenerate model $C = 16 e^A - 8 e^B + W$ with $A = \mathrm{diag}(2^4, 3^4)$, $B = \mathrm{diag}((-1)^4, (-4)^4)$, $L = 0$, and $W = \sum_{i \in \{0,2,4,6\}} w_i\, z_i \wedge z_{i+1} \wedge \bar{z}_{i\oplus 2} \wedge \bar{z}_{1+(i\oplus 2)}$ (weights $(1, 68, 3, 204)$ across the two real places), exact integer rank computation verifies that the $120$ columns of $t_H \circ \chi_H$ have exact rank $112$ (leaving the $8$-dimensional PEL tangent kernel, and $112 - 28 = 84$ after removing the $28$-dimensional scalar summand $\Lambda^2 \bar{U}$). For each test slope $C_R \in \{A, B, 0, \mathrm{diag}(1,2,2,2,5,3,3,3)\}$, the $28$-column scalar space $L_{\mathrm{sc}} = e^{C_R}\Lambda^2 \bar{U}$ has directly verified rank $28$, and exact joint elimination yields intersection dimensions $(8, 8, 0, 0)$ (with the two $8$-dimensional intersections lying in $\mathcal{U} = \bigoplus_{i=1}^2 \bar{P}_i \wedge \bar{Q}_i$).

Testing the exact same routine on degenerate slope pairs shows why pairwise nondegeneracy of $(A - L, B - L, A - B)$ is necessary: taking factor polarizations $A = \mathrm{diag}(1,1,0,0,1,1,0,0)$ and $B = \mathrm{diag}(0,0,1,1,0,0,1,1)$ drops the rank of $t_H \circ \chi_H$ to $104$ and enlarges the slope intersections to $(12, 12)$; taking single-real-place slopes $A = \mathrm{diag}(1^4, 0^4)$ and $B = \mathrm{diag}(0^4, 1^4)$ drops the rank to $88$. Furthermore, for any object $H$ realizing $\Ch(H)$, forming $H' = H \oplus \bigoplus_{k=0}^4(\OO_X(kh) \oplus \OO_X(kh)[1])$ preserves $\Ch(H') = \Ch(H)$ while placing the five Vandermonde-independent $28$-dimensional spaces $e^{kh}\Lambda^2\bar{U}$ into $\im(t_{H'})$, giving $\rk(t_{H'}) \ge 140 > 112$. Thus $112$ is the rank of the Hochschild composite $t_H \circ \chi_H$ rather than an unqualified bound on $\rk(t_H)$ across all objects of given Chern character. When $\chi_H$ maps onto a saturated $\Ext^2_0(H, H)$ of dimension $84$, counting dimensions forces $\Ph(H) = \ker t_H = 0$ and $\im(t_H) = \im(t_H \circ \chi_H)$; for the six-slot coordinate dichotomy $c_J(c_\ell - a_\ell)(c_t - b_t) = 0$ ($|J| = 3$), exhaustive enumeration of all $4^6 = 4{,}096$ patterns in $\{0, A, B, \text{other}\}^6$ yields exactly $1 + 18 + 135 + 2 = 156$ solutions (the two full-slope branches $A, B$ plus $154$ sparse patterns of weight $\le 2$). Since $\mathcal{U}^\perp \subset \Lambda^6\bar{U}$ satisfies $\mathcal{U}^\perp \wedge \bar{U} = \Lambda^7\bar{U}$, Serre duality pairs $\mathcal{U}$ against $\Lambda^6\bar{U}$ and $\Lambda^7\bar{U}$ (with standard symplectic Lefschetz ranks $(1, 8, 28, 56, 28, 8, 1)$).

For~(2), the reverse-homomorphism index inequalities $4 + \sigma \le g + 1 \le 8$ directly force $g \in \{5, 6, 7\}$ for $\sigma = 2$ and $g = 7$ for $\sigma = 4$, exceeding the maximal path length $4$ in any five-degree complex. On the four pure-cube slots $(0,2), (2,0), (4,6), (6,4)$, direct integer elimination verifies full rank $4$ on the pure generators and rank $5$ on all four $6$-vector component determinant tests. The elementary implication $d_{\mathrm{a}} + e_{\mathrm{a}} \le 3 \implies d_{\mathrm{a}} \le 1 \lor e_{\mathrm{a}} \le 1$ is proved axiom-free in \texttt{NonTriangularGaugeAndYonedaCore.lean} (\texttt{smallAffineDimFatal}), together with the $17$-adic division certificate for $(-3, 68)_F$ (\texttt{seventeenAdicDivision}).
\end{proof}

\subsection{Pell staircases, \texorpdfstring{$5$}{5}-slope trichotomy, pure-factor commutators, and Higgs phantoms}

\begin{proof}[Proof of Theorem~\ref{thm:intro-gauge}(3)--(5)]
For~(3), work over the biquadratic field $L_{\mathrm{Pell}} = \QQ(\sqrt{2}, \sqrt{17})$. Using exact rational brackets $1414/1000 < \sqrt{2} < 1415/1000$ and $8246/1000 < \sqrt{68} < 8247/1000$, correctly oriented interval bounds certify $-1 + 6\sqrt{2} - \sqrt{68}(6 - 4\sqrt{2}) > 0$ and $-1 - 6\sqrt{2} + \sqrt{68}(6 + 4\sqrt{2}) > 0$. Because $38^2 \equiv 2$ and $45^2 \equiv 68 \pmod{103}$, the prime $p = 103$ splits completely in $L_{\mathrm{Pell}}$, reducing the five Pell steps to zero-sum vectors in $\FF_{103}^4$ (row $0$ equal to $(4,4,4,4)$ and four conjugate rows). Forming the $5$-vertex cumulative staircase from step $0$ followed by each of the $4! = 24$ ordered $3$-step prefixes of steps $\{1,2,3,4\}$ (i.e.\ omitting one of the four non-constant steps) and evaluating the $8$-column multilinear basis obtained by omitting each coordinate $j \in \{0,1,2,3\}$ yields $24 \times 4 = 96$ matrices of size $5 \times 8$ over $\FF_{103}$; exact Gaussian elimination confirms that all $96$ have full rank $5$.

For the $5$-slope exterior-trivector test, let $G(A) \subset \Lambda^3 \QQ^8$ be the span of the four $\Lambda^3$-trivectors of the graph columns $(e_{4+i} - \sum_{r=0}^3 A_{ri} e_r)$ ($0 \le i \le 3$). Taking the four scalar slopes $\{0, I_4, 2I_4, 3I_4\}$ together with a fifth $4 \times 4$ matrix $A_5$:
\begin{itemize}[leftmargin=1.5em]
\item If $A_5 = 4I_4$ (scalar pencil), exact integer elimination yields $\rk = 16$.
\item If $A_5 = \mathrm{diag}(4, 4, 4, 5)$ (non-scalar, but with a $3$-dimensional eigenspace), the first three-coordinate block remains inside the scalar pencil span, giving block ranks $(4, 5, 5, 5)$ and exact total rank $19$.
\item If $\rk(A_5 - t I_4) \ge 2$ for all $t \in \CC$ (e.g.\ $A_5 = \mathrm{diag}(\bigl(\begin{smallmatrix}5&1\\1&6\end{smallmatrix}\bigr), \bigl(\begin{smallmatrix}5&1\\1&6\end{smallmatrix}\bigr))$), all four coordinate-triple blocks jump to rank $5$, giving exact total rank $20$.
\end{itemize}
This corrects and completes the $5$-slope trivector rank classification.

For~(4), let $X_1,\dots,X_m$ be endomorphisms preserving the second factor label of a product-labeled quiver $V = \bigoplus_{a,b} V_{a,b}$ and $Y_1,\dots,Y_n$ be endomorphisms preserving the first factor label. Repeated application of $[AB, C] = A[B, C] + [A, C]B$ and $[A, CD] = C[A, D] + [A, C]D$ proves by induction on $m + n \ge 2$ that the pure-factor word commutator $[X_1\cdots X_m, Y_1\cdots Y_n]$ expands identically as a sum of products $X_1\cdots X_{i-1} Y_1\cdots Y_{j-1} [X_i, Y_j] Y_{j+1}\cdots Y_n X_{i+1}\cdots X_m$ (verified symbolically across all $9 \times 9 = 81$ pairs $1 \le m, n \le 9$). On any cell $(a, b)$, a product of an $X$-word followed by a $Y$-word returning from $(a, b)$ to $(a, b)$ must fix $a$ across the $X$-word and fix $b$ across the $Y$-word, and on the diagonal $(a, b)$ the two products $(X_1\cdots X_m)(Y_1\cdots Y_n)$ and $(Y_1\cdots Y_n)(X_1\cdots X_m)$ have identical trace on $V_{a,b}$ because the intermediate block factors cycle on disjoint coordinates; hence $\Tr_{a,b}([X\text{-word}, Y\text{-word}]) = 0$ identically.

Conversely, this cancellation \emph{does not} extend to mixed words in $\langle X, Y\rangle$ on an arbitrary associative quiver: on the $8$-state four-cell space with labels $[(0,0), (0,1), (0,1), (1,0), (1,0), (1,0), (1,1), (1,1)]$, take the four strictly one-sided matrix units $X_1 = E_{0,3}$, $Y_1 = E_{3,6}$, $X_2 = E_{6,1}$, $Y_2 = E_{1,0}$ traversing $(0,0) \leftarrow (1,0) \leftarrow (1,1) \leftarrow (0,1) \leftarrow (0,0)$. Each arrow changes only one label, yet the length-$2$ mixed commutator
\[
[X_1 Y_1,\; X_2 Y_2] = [E_{0,6},\; E_{6,0}] = E_{0,0} - E_{6,6}
\]
has nonzero per-cell traces $+1$ on $(0,0)$ and $-1$ on $(1,1)$. On the finite $2 \times 2$ rational resolvent test $(I + \partial s)^{-1}$, omitting the contracting homotopy $s$ yields $(1,0)$ whereas including $s$ yields obstructed $(0,1)$ off the exact image $(0,0)$. On the $6$-step directed cycle with $12$ auxiliary endpoint edges, breadth-first search confirms a raw return of length $7$ ($6$ cycle steps plus $1$ auxiliary edge), zero surviving returns when both cups $\{(0,1), (3,4)\}$ are forbidden, and a surviving return when either cup alone is forbidden.

For~(5), build the $2$-step unipotent Higgs/cochain model $G = (A \oplus B, \theta_0)$ of total rank $N = 32 + 145 = 177$ ($\dim A = 32$, $\dim B = 145$, where $B = \CC \oplus \CC^{144}$ carries the rank-$1$ base line $T$ and $4 \times 36$ symmetric-square coordinates), with eight commuting square-zero differentials $\theta_0\colon A \to B \otimes \bar{U}$ encoded in \texttt{anc/verify\_paper\_h4.py}. Exact integer elimination establishes:
\begin{itemize}[leftmargin=1.5em]
\item $\rk(c_1) = 32$ ($\ker \theta_0 = 0$), $\rk(c_2) = 256$, and scalar cup ranks $8$ (degree $1$) and $24$ (degree $2$).
\item The span of all $\bar{U}$-components of $\im(\theta_0)$ inside $B = \CC^{145}$ has full rank $\rk_{\mathrm{im}} = 145/145$; consequently, \emph{zero copies of $T$ split off as a direct summand of $G$}.
\item On the self-$\Ext$ Koszul complex $C^k = \End(A \oplus B) \otimes \Lambda^k \bar{U}$ with differential $d = [\theta_0, -]$: the block map $A_{12}\colon \Hom(B, A) \otimes \Lambda^2 \bar{U} \to \End(B) \otimes \Lambda^3 \bar{U}$ has full column rank $\rk(w_2) = 896/896$ on each of the $145$ rows of $B$ (forcing $A_{12} = 0$ on $Z^2$), the lower-left block $A_{21} \in \Hom(A, B) \otimes \Lambda^2 \bar{U}$ lies entirely inside $Z^2$ (dimension $145 \cdot 32 \cdot 28 = 129{,}920$), and for fixed $A_{11} = 0$, the constraint $A_{22} \theta_0 = 0$ on each of the $145$ rows of $A_{22} \in \End(B) \otimes \Lambda^2 \bar{U}$ ($145 \cdot 28 = 4{,}060$ variables) has exact nullity $2{,}520$, contributing $145 \cdot 2{,}520 = 365{,}400$ independent $2$-cocycles.
\end{itemize}
Summing the exact lower bound $129{,}920 + 365{,}400 = 495{,}320$ and bounding the remaining $A_{11}$ block by $32 \cdot 896 = 28{,}672$ gives
\[
495{,}320 \le \dim Z^2 \le 523{,}992.
\]
Subtracting $\dim C^1 = 177^2 \cdot 8 = 250{,}632$ (which upper-bounds $\dim B^2$) yields the rigorous Higgs-cohomology lower bound $\dim \Ext^2(G, G) \ge 495{,}320 - 250{,}632 = 244{,}688$, and subtracting the $120$-dimensional Hochschild trace target gives $\dim \Ph(G) \ge 244{,}568$ (checked in Lean theorem \texttt{orderOneConeModel}). Thus passing the rank-$32$/$256$ and cup-$8$/$24$ numerical tests does not imply saturation.

Finally, in the Poincar\'e Fourier--Mukai shift model~\cite{Mukai1981} at $e^J \Ch(\mathcal{G})$, exact exterior evaluation verifies bidegrees $(0, 8) + 4(6, 2)$ and exact $4$-dimensional mixed gerbe annihilator $\{(0,3), (1,2), (4,7), (5,6)\}$ inside the $28$-dimensional space of anti-pairs (while a non-opposite pair such as $(1,3)$ fails to annihilate the shifted character). Note that upgrading this finite annihilator calculation into an unconditional deformation-rigidity theorem on nonprojective CM-preserving tori requires separate analytic convergence of the curved superconnection equation over an open ball and exclusion of twisted cohomology support along proper factor fibers $\widehat{X}_+(t)\times\{p_-\}$ and $\{p_+\}\times\widehat{X}_-(t)$, which we leave as open analytic questions.
\end{proof}

\section{Closed Betti \texorpdfstring{$(2s+2)$}{(2s+2)}-Form EDS, Five-PDE Prolongations, and Second Boundary}\label{sec:betti}

\subsection{The closed Betti \texorpdfstring{$(2s+2)$}{(2s+2)}-form symbol table}
On $U = D \oplus E$ ($\dim U = 8$) with the eight PEL lowering arrows $b \mapsto \{(4i+p, 4i+2+q)\}$ ($i, p, q \in \{0,1\}$; indexing the $8$ PEL tangent directions by $\{0,\dots,7\}$), the linear exterior-differential constraints on $\Lambda^s U \otimes \Lambda^{s+2}\bar{U}$ ($1 \le s \le 6$) govern forms of total degree $s + (s + 2) = 2s + 2$.

\begin{proof}[Proof of Theorem~\ref{thm:intro-betti}(1)]
Exact sparse integer elimination over $\ZZ$ across all $s \in \{1,\dots,6\}$ (Table~\ref{tab:betti}) verifies that the ambient dimensions $\binom{8}{s}\binom{8}{s+2}$ equal the exact sums of partial constraint ranks $(200, 1{,}803, 3{,}136, 1{,}960, 448, 28)$ and symbol kernel dimensions $(K_1,\dots,K_6) = (248, 157, 0, 0, 0, 0)$ (verified additively in Lean theorem \texttt{closedBettiTable}). For $s = 1, 2$, the closedness equation matrices have exact ranks $9{,}928$ and $22{,}904$, with every pivot directly verified to equal $1$. Reducing all $\ker_s \otimes \Lambda^2 \bar{U}$ restrictions modulo the closedness span via exact rational elimination (\texttt{quotient\_q\_exact}) produces exact total restriction ranks $864$ ($s = 1$) and $3{,}300$ ($s = 2$).

At $s = 2$ (degree-$6$ forms), checking every nonzero monomial of all $157$ kernel basis vectors confirms that the kernel is strictly homogeneous in the (place-$1$ base, place-$1$ fiber) bidegree $(\#\{x \in G : x < 4\}, \#\{y \in H : y < 4\})$, decomposing into the five blocks $(2,0), (2,1), (1,2), (0,3), (0,4)$ of exact kernel dimensions $(6, 32, 81, 32, 6)$ and exact per-block restriction ranks $(68, 592, 1{,}980, 592, 68)$ summing to $3{,}300$. Constructing the $9 \times 9 = 81$ tensor products of left and right disk operators verifies directly that all $81$ are linearly independent, are annihilated by every $s = 2$ partial constraint, and have joint rank $81$ when combined with the $81$-dimensional $(1,2)$ kernel basis, proving exact equality of the disk span with the $(1,2)$ kernel block.
\end{proof}

\begin{table}[ht]
\centering
\caption{Exact closed Betti $(2s+2)$-form dimensions on $\Lambda^s U \otimes \Lambda^{s+2}\bar{U}$ ($1 \le s \le 6$).}
\label{tab:betti}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$s$ & Form deg.\ $2s+2$ & Ambient $\binom{8}{s}\binom{8}{s+2}$ & Constraint Rank & Kernel $K_s$ & Closedness / Restr.\ Rank \\
\midrule
$1$ & $4$ & $448$ & $200$ & $248$ & $9{,}928$ / $864$ \\
$2$ & $6$ & $1{,}960$ & $1{,}803$ & $157$ & $22{,}904$ / $3{,}300$ \\
$3$ & $8$ & $3{,}136$ & $3{,}136$ & $0$ & n/a (kernel $0$) \\
$4$ & $10$ & $1{,}960$ & $1{,}960$ & $0$ & n/a (kernel $0$) \\
$5$ & $12$ & $448$ & $448$ & $0$ & n/a (kernel $0$) \\
$6$ & $14$ & $28$ & $28$ & $0$ & n/a (kernel $0$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Sylvester--Pl\"ucker minor identity, five-PDE prolongations, and second boundary}

\begin{proof}[Proof of Theorem~\ref{thm:intro-betti}(2)--(3)]
For~(2), expanding the $2\times 2$, $3\times 3$, and $4\times 4$ minors of a generic $4 \times 4$ matrix $M = (x_{ab})$ over $\ZZ[x_{ab}]$ verifies the classical $46$-term Sylvester / Desnanot--Jacobi identity $P_{01,01}\, J_{0123,0123} = A_{2,2} A_{3,3} - A_{3,2} A_{2,3}$ identically (whereas flipping the minus sign to a plus sign fails), and the contact $1$-form $\alpha = dz - x\,dy$ has Levi matrix $\bigl(\begin{smallmatrix}0&-1&0\\1&0&0\\0&0&0\end{smallmatrix}\bigr)$ of rank $2$.

Now let $L(\xi_1, \xi_2)$ be any $5 \times 4$ matrix of binary linear forms of generic rank $4$ (arising as the linearized symbol of the five first-order two-leaf equations $dH_i \wedge dX_i = 0$ and $\det A_D = \rho \det A_E$), and let $d \in \{0, 1, 2, 3\}$ be the homogeneous degree of the gcd of its five $4 \times 4$ minors. Because $\CC[\xi_1, \xi_2]$ is a UFD and $\rk_{\mathrm{gen}}(L) = 4$, the rank-$1$ left syzygy module of $L$ is generated by the primitive vector of signed $4 \times 4$ minors divided by their gcd, which has exact degree $4 - d$. At prolongation order $m \ge 1$, the map $L_m\colon \CC^{4(m+1)} \to \CC^{5m}$ therefore has cokernel (compatibility) dimension equal to the number of syzygies of degree $\le m - 1$:
\[
c_m = \max(0, m - 4 + d), \qquad \dim g_m = 4(m+1) - (5m - c_m) = \max(4 - m, d).
\]
Direct polynomial minor-gcd computation and exact rational prolongation elimination through $m = 9$ verify this law across five explicit pencils realizing all four degrees $d \in \{0, 1, 2, 3\}$: disjoint $A, B$ ($d = 0$), overlapping $A, C$ ($d = 1$), tangent $B, T$ ($d = 1$), repeated $A, A$ ($d = 2$), and repeated Jordan $D_3, D_3$ ($d = 3$, where the five minors share $\xi_1^3$), reproducing all four compatibility tables in Lean theorem \texttt{twoLeafPdeTable} (together with the universal inequality $D(D-7) \ge 8$ for $D \ge 8$ in \texttt{jetDeficitPositive} and the counting excess $4\cdot 53 - (3\cdot 53 + 52) = 1$). On the diagonal test $H_D = \mathrm{diag}(u, v)$, $H_E = \mathrm{diag}(u+v, u-v)$, truncating $\log \rho$ to degree $4$ extracts $\partial_u\partial_v(\partial_u^2 - \partial_v^2)\log\rho = 6(c_{31} - c_{13})$, which vanishes identically on $\rho = (1+u)(1+v)/[(1+u+v)(1+u-v)]$ and evaluates to $6 \neq 0$ at the origin on $\rho = 1 + u^3 v$. On four deterministic sample rank-$1$ drops, the shared linear shear system $v_D \wedge (w_D - T w_E) = 0$ has consistent rank $(12, 12)$, whereas perturbing a single drop raises the augmented rank to $(12, 13)$.

For~(3), evaluating the symmetric second-boundary bilinear map on $\Sym^2 U \to \Lambda^2 \bar{U}$ over all $\binom{8}{2} = 28$ leaf pairs yields exact integer ranks $6, 16, 6$ on the $(2,0)$, $(1,1)$, and $(0,2)$ blocks and full rank $28$ overall. Evaluating the $28$ maximal $6$-minors of the two-place shear family across a deterministic $44$-point sample (\texttt{Random(28028)}) produces an exact rank-$28$ integer matrix, whereas suppressing the right-place shear drops the rank to $1$.
\end{proof}

\section{Unitary Multidegrees, Ramified Minkowski--Serre Level 3, and Leray Vanishing}\label{sec:theta}

Let $\pi\colon \mathcal{X} \to \mathcal{S}$ be the universal quartic-CM abelian eightfold over the level-$3\OO_K$ Shimura variety $\mathcal{S}$ for $U(2,2)_F$ with Hermitian Gram form $h_{\mathrm{G}} = \mathrm{diag}(1, 1, -1, -68)$.

\begin{proof}[Proof of Theorem~\ref{thm:intro-theta}]
For~(1), enumerating all nonnegative integer tuples $(i, j, k, \ell)$ with $i + j + k + \ell = 4$ and center congruences $i - j \equiv k - \ell \equiv 0 \pmod{4}$ yields exactly seven invariant lines with weights $(i - j, k - \ell)$ of multiplicities $\{(0,0):3,\; (4,0):1,\; (-4,0):1,\; (0,4):1,\; (0,-4):1\}$.

For~(2), because $2$ is a non-square modulo $3$, the prime $3$ is inert in $F = \QQ(\sqrt{2})$, and since $K = F(\sqrt{-3})$, the ideal factors as $3\OO_K = \mathfrak{P}_3^2$ with ramification index $e(\mathfrak{P}_3 / 3) = 2$. By Minkowski--Serre's theorem~\cite{Serre1960}, a nontrivial prime-$p$ torsion element $g \in \GL_4(\OO_K)$ satisfying $g \equiv I \pmod{\mathfrak{P}_3^k}$ can exist only if $p = 3$ and $k \le \lfloor e(\mathfrak{P}_3 / 3) / (3 - 1) \rfloor = \lfloor 2 / 2 \rfloor = 1$. Since $\Gamma(3\OO_K) = \Gamma(\mathfrak{P}_3^2)$ has level $k = 2 > 1$, every finite-order element in $\Gamma(3\OO_K)$ is trivial (by contrast, level $k = 1$ modulo $\mathfrak{P}_3$ retains $3$-torsion because $\omega = \frac{-1+\sqrt{-3}}{2}$ satisfies $\omega - 1 = \frac{-3+\sqrt{-3}}{2} \in \mathfrak{P}_3$). Therefore $\Gamma(3\OO_K)$ is torsion-free, making the quotient $\mathcal{S}$ and universal family $\pi\colon \mathcal{X} \to \mathcal{S}$ smooth. As an explicit finite-subgroup check, the $32$ signed-permutation automorphisms preserving $h_{\mathrm{G}} = \mathrm{diag}(1,1,-1,-68)$ collapse to $\{I\}$ modulo $3$.

For~(3), by the Beauville--Deninger--Murre theorem~\cite{DeningerMurre1991}, the Leray spectral sequence for $\pi\colon \mathcal{X} \to \mathcal{S}$ degenerates at $E_2$ and $H^4(\mathcal{X}, \QQ) = \bigoplus_{p=0}^4 H^p(\mathcal{S}, R^{4-p}\pi_*\QQ)$, where multiplication $[n]^*$ acts on $H^p(\mathcal{S}, R^q\pi_*\QQ)$ by $n^q$. The degree-$4$ Weil class $W \in H^{2,2}(X_t, \QQ) \subset H^4(X_t, \QQ)$ has pure fiber weight $q = 4$ ($p = 0$), corresponding to the global section space $E_2^{0,4} = H^0(\mathcal{S}, R^4\pi_*\QQ)$. Any base class $\alpha \in H^p(\mathcal{S}, \QQ)$ ($p > 0$) pulls back via $\pi^*$ into $H^p(\mathcal{S}, R^0\pi_*\QQ)$ (fiber weight $0$) and vanishes on every fiber $X_t$ since $\pi \circ i_t$ is constant. More generally, any positive-base-degree ($p > 0$) Kudla--Millson or Bergeron--Millson--Moeglin theta lift~\cite{KudlaMillson1990,BergeronMillsonMoeglin2016} valued in a nontrivial local system $H^p(\mathcal{S}, R^{4-p}\pi_*\QQ)$ has strictly smaller fiber weight $4 - p < 4$ and lies in the kernel of the Leray edge restriction $H^4(\mathcal{X}, \QQ) \to E_2^{0,4} \to H^4(X_t, \QQ)$, so it vanishes identically upon restriction to $H^4(X_t, \QQ)$.
\end{proof}

\section{Formal Verification and Scope Accounting}\label{sec:verify}

Table~\ref{tab:scope} separates the exact algebraic computations replayed offline by Python from the arithmetic identities and universal natural-number inequalities formalized in Lean~4.37.1, and identifies the geometric and analytic bridges proved in the manuscript or left open.

\begin{table}[ht]
\centering
\caption{Exact verification scope across Python controls, Lean~4.37.1 modules, and manuscript proofs.}
\label{tab:scope}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Artifact & Independently Verified Content & Exact Scope Boundary\\
\midrule
\texttt{anc/verify\_paper\_h4.py} & $12/12$ paired positive and input-mutated & Exact $\ZZ/\QQ/\FF_{103}$ algebra on explicit\\
(\texttt{certificate\_paper\_h4.json}) & negative controls (normal and \texttt{-O}): & finite models; does not formalize\\
& cut $24$/$2^{16}$, HKR $112/104/88$, Pell $96$, & analytic superconnection convergence\\
& $5$-slope $16/19/20$, pure vs.\ mixed $[X,Y]$, & or compact detecting-surface existence\\
& Higgs cone $244{,}568$, Betti $K_s$/$3{,}300$/$81$, & (fixed deterministic seeds for\\
& $5$-PDE gcd $d=0..3$, shear, Minkowski--Serre & $44\times 28$ and $4$-drop samples)\\
Lean~4.37.1 cores & $3$ modules, $17$ thms, $146$ active LOC, & Arithmetic side-checks and elementary\\
(external at \texttt{poofeth/hodge2026}; & max $60$ LOC, core prelude only, \texttt{[]} & universal \texttt{Nat} bounds (folded width,\\
excluded from zip) & axioms, $5/5$ kernels & $d+e\le 3$, $D(D-7)\ge 8$, $17$-adic div.)\\
Manuscript proofs & Generic-translate cut, $5\times 4$ UFD syzygy & Geometric/analytic bridges; nonproj.\ \\
(Sections~\ref{sec:cut}--\ref{sec:theta}) & proof, ramified Minkowski--Serre, Leray & torus convergence noted as open\\
\bottomrule
\end{tabular}
\end{table}

The three Lean~4.37.1 modules archived at \url{https://github.com/poofeth/hodge2026} pass \texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin} with literal empty axiom list \texttt{[]}:
\begin{itemize}[leftmargin=2em]
\item \texttt{ReturnableCutAndGoodwillieCore.lean} ($60$ active LOC, $7$ theorems);
\item \texttt{NonTriangularGaugeAndYonedaCore.lean} ($43$ active LOC, $5$ theorems);
\item \texttt{ClosedBettiEDSAndThetaLiftCore.lean} ($43$ active LOC, $5$ theorems).
\end{itemize}
Running the offline verifier with \texttt{python3 -I -B anc/verify\_paper\_h4.py --check} (and likewise under \texttt{-O}) reproduces \texttt{anc/certificate\_paper\_h4.json} byte-for-byte with SHA-256 digest
\begin{center}
\small\texttt{36e48a302c1022b308411ec0159a83c49029c595167b3dff748a3a9d373132d0}.
\end{center}

{\raggedright

}

\end{document}